\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,color,hyperref}
\definecolor{ink}{rgb}{0.08,0.19,0.31}
\definecolor{sea}{rgb}{0,0.37,0.36}
\newtheorem*{main}{Theorem}
\newcommand{\sect}[1]{\section{\color{ink}#1}}
\newcommand{\sub}[1]{\subsection{\color{sea}#1}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\Tr}{\operatorname{Tr}}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{sea} J419-B\quad / \quad R26 \hfill PREPRINT MANUSCRIPT\quad 19 DECEMBER 2026}\par
{\color{ink}\noindent\rule{\textwidth}{1pt}\par}
\vspace{6pt}
{\noindent\LARGE\bfseries\color{ink}Exact vacuum products with locally neutral\\[4pt]configuration tests on a massive circle\par}
\vspace{8pt}
{\noindent Lin Tao\par Independent Researcher, Shanghai, China\par ORCID: 0009-0004-1291-515X\par}
\vspace{6pt}
\noindent\textbf{Abstract.}
We determine the order of the least mean energy needed to decorrelate two arcs in the massive interacting \(\lambda\phi^4_2\) model while preserving their vacuum restrictions. Configuration tests integrate to zero separately on each arc. All smooth local momentum tests remain available. For a closing gap \(d\) the cost is of order \(d^{-1}\). Two configuration Weyls give the lower bound for arbitrary normal states. For the upper bound we transfer the constant oscillator momentum, rotate two copies in a fermion representation and compensate their charges in the other gap. We control the original Wick interaction by summing closed contractions and estimating spatially integrated open kernels.
\sect{Statement and conventions}
On \(S_L=\mathbb R/L\mathbb Z\) fix \(m,\lambda>0\). In the massive free Fock representation put
\[
 \omega=(-\partial_x^2+m^2)^{1/2},\quad H_m=d\Gamma(\omega),\quad
 V=\lambda\int_{S_L}:\phi(x)^4:_m\,dx,\quad h=H_m+V-E_0.
\]
Wick ordering uses the massive free variance. Here \(E_0\) is the bottom of \(H_m+V\), and \(\Omega\) denotes its normalized interacting ground vector. For real smears, \([\phi(g),\pi(f)]=i\int gf\) and
\(\phi(g)=a((2\omega)^{-1/2}g)+a^*((2\omega)^{-1/2}g)\).
The arcs \(A_d,B_d\) have fixed positive lengths. Their complementary gaps have lengths \(d\) and at least \(g_*>0\). Use
\[
 \mathcal C_m(I)=\{W(g,f)=e^{i(\phi(g)+\pi(f))}:
 g,f\in C_c^\infty(I;\mathbb R),\ \int_I g=0\}'' .
\]
For each arc this is the von Neumann algebra generated by the indicated Weyls. There is no integral restriction on \(f\). Denote by \(I_d\) the infimum of the extended mean \(\rho(h)\) over normal states on the full Hilbert space satisfying
\[
 \rho(XY)=\langle X\rangle_\Omega\langle Y\rangle_\Omega
 \quad (X\in\mathcal C_m(A_d),\ Y\in\mathcal C_m(B_d)).\tag{1}
\]
\begin{main}
There exist \(c,C,d_0>0\) such that \(c/d\le I_d\le C/d\) for every \(0<d<d_0\). A normal state on two copies can satisfy (1) separately on each copy with summed mean of \(h_1+h_2\) at most \(C/d\), enlarging \(C\) if needed.
\end{main}
This is a variational statement about the first energy moment. No purity, energy variance or particle cutoff is imposed. We claim neither a sharp coefficient nor physical implementation of the auxiliary transformations.

\paragraph{Relation to the full-algebra result.}
For the same massive interacting circle and complete time-zero local Weyl algebras, the predecessor \cite{R22} proves the sharp leading cost $\log(1/(md))/(2\pi d)$, using field averages that are not among the present locally neutral configuration tests. The theorem above is a separate observation class, not a replacement of that result; in particular its upper construction is needed to remove the logarithmic penalty. All arguments for the restricted algebra are given here.

\paragraph{Locality of neutrality.}
For unit-integral bumps \(u_A,u_B\) in the two arcs the configuration Weyl of \(u_A-u_B\) is outside even the joined algebra. Indeed momentum Weyls with smooth test equal to one on the first arc and zero on the second commute with the join, yet a suitable real multiple detects the difference by its Weyl phase. Thus global neutrality of a difference cannot be used to infer a product law for its individual averages.

\sect{The original form and the true input}
We use the compact Nelson realization, its unique ground state and the Feynman--Kac--Nelson formula \cite{circle}. Let \(V_\epsilon\) use a smooth even nonnegative probability convolution of width \(\epsilon\), periodized from a fixed compact profile, and its own massive free Wick subtraction. Include \(\epsilon=0\) for \(V\). For every \(\tau>0\) we have, uniformly,
\[
 (V_\epsilon)_-\le\tau H_m+C_\tau,\qquad
 h\ge(1-\tau)H_m-C'_\tau .\tag{2}
\]
Here the first negative part is taken after spatial integration. We give the details needed for removal of the regulator.

A further Fourier cutoff \(M\) gives variance \(v_M=O(\log(2+M))\), and the minimum of \(z^4-6v_Mz^2+3v_M^2\) is \(-6v_M^2\). Under the Gaussian reference probability \(\mathcal G\), Wick isometry bounds the squared \(L^2\) tail by
\[
 C\sum_{|n|>M} w_n(w*w*w)(-n)
 \le C\log^2(2+M)/M,\qquad w_n=(1+|n|)^{-1}.
\]
The last estimate uses \(w^{*j}(n)\le C_j\log^{j-1}(2+|n|)/(1+|n|)\). One assigns an omitted index to one of the four slots and uses that all mollifier Fourier multipliers have modulus at most one. In each convolution split at \(|k|\le|n|/2\), \(|n-k|\le|n|/2\) and the remainder. The first regions add one harmonic logarithm, while the region beyond \(2|n|\) uses an inverse-square tail. This also proves \(V_\epsilon\to V\) in Gaussian \(L^2\) by finite-mode convergence.

Gaussian hypercontractivity \cite{gross} bounds the tail in \(L^p\) by \(Cp^2M^{-a}\) for some \(a>0\). At level \(-u\) take \(M\) of order \(e^{c\sqrt u}\) with \(c\) small so the cutoff stays above \(-u/2\). Markov with \(p=\lfloor u\rfloor\) gives probability at most \(\exp(-c'u^{3/2})\) for large \(u\). Thus all finite exponential moments of the negative part are uniformly bounded. On a normalized free form vector the Gaussian entropy bound is \(2\langle H_m\rangle/m\). Entropy duality applied to \(s(V_\epsilon)_-\), followed by division by arbitrarily large \(s\), gives (2). The closed form domain is
\(D(H_m^{1/2})\cap D(V_+^{1/2})\), by adding the positive term first and using the infinitesimal negative bound. In particular finite interacting mean implies finite free mean by positive spectral summation.

We will use the stronger input property \(\Omega\in D(H_m)\). With \(P_t\) the free Ornstein--Uhlenbeck semigroup, conditional H\"older gives
\[
 |e^{-th}g|\le e^{tE_0}(P_t|g|^{3/2})^{2/3}
 \left(\mathbb E_x e^{3\int_0^t V_-(X_s)\,ds}\right)^{1/3}.
\]
For \(g\in L^2\) the first function is in \(L^8\) by the large-time free \(L^{4/3}\to L^{16/3}\) estimate. The second is in \(L^8\) by Jensen and stationarity using \(\int e^{8tV_-}d\mathcal G\). Taking \(g=\Omega\) gives \(\Omega\in L^4\), so \(V\Omega\in L^2\) by fourth chaos. On Fourier-cylinder polynomials the ground equation gives \(q_m(z,\Omega)=\langle z,(E_0-V)\Omega\rangle\), where \(q_m\) is the free form. These polynomials lie in the interacting form domain and are a free form core by the occupation basis. Continuity in that form norm proves the asserted operator-domain inclusion.

\sect{A lower bound for every normal competitor}
Unwrap the closing gap as \((0,d)\).
Choose a nonzero nonnegative \(b\in C_c^\infty((-1/10,1/10))\). Put \(b_A(u)=b(u+1)\), \(b_B(u)=b(u-2)\), and
\[
 g_{j,d}(x)=d^{-1}b_j''(x/d).
\]
Each test integrates to zero on its own arc. For every sufficiently small gap the supports fit. Put \(v_j=(2\omega)^{-1/2}g_{j,d}\), \(k_n=2\pi n/L\), and use \(\widehat b(\xi)=\int e^{-i\xi u}b(u)\,du\). Their massive free Gram matrix has limit
\[
 \begin{aligned}\langle v_i,v_j\rangle &
 =\frac1{2L}\sum_n
 \frac{(dk_n)^4\overline{\widehat b_i(dk_n)}\widehat b_j(dk_n)}
 {\sqrt{k_n^2+m^2}}
 \\ &\longrightarrow
 G_{ij}=\frac1{4\pi}\int_{\mathbb R}|\xi|^3
 \overline{\widehat b_i(\xi)}\widehat b_j(\xi)\,d\xi .\end{aligned}
\]
The zero term vanishes. After rescaling the integrand is bounded near zero by \(C|\xi|^3\), with rapid tails. The Gram limit is positive definite since the two translated bumps are linearly independent and the weight is positive almost everywhere. More importantly,
\[
 G_{AB}=\frac{3}{\pi}\iint \frac{b_A(u)b_B(v)}{(u-v)^4}\,du\,dv>0 .
\]
Indeed insert \(e^{-s|\xi|}\) and use \(12\Re(s-i(u-v))^{-4}\) for the Fourier integral of the damped cubic weight. The supports are disjoint, justifying the limit. This nonzero cross term is the step a Poincar\'e estimate cannot supply.

Let \(\omega_{\rm fr}\) denote the massive free vacuum state and \(W_j=W(g_{j,d},0)\). The two Weyls commute. Their free joint expectation differs from the product of their free means by an absolute amount tending to
\[
 \kappa=e^{-(G_{AA}+G_{BB})/2}(1-e^{-G_{AB}})>0.
\]
To compare to arbitrary states, let \(E_d=\operatorname{span}_{\mathbb C}\{v_A,v_B\}\). For each vector,
\[
 \|\omega^{-1/2}v_j\|^2
 =\tfrac12\langle g_{j,d},(-\partial_x^2+m^2)^{-1}g_{j,d}\rangle
 \le \tfrac d2\|b_j'\|_2^2 .
\]
This follows by writing \(g_{j,d}=\partial_x b_j'(x/d)\) and using the multiplier \(k^2/(k^2+m^2)\le1\). The inverse Gram matrices stay bounded. Weighted Cauchy--Schwarz then gives \(\Pi_{E_d}\le Cd\,\omega\), hence \(N_{E_d}\le Cd H_m\) in forms.

In the two-mode reduction the nonvacuum probability is bounded by \(\rho(N_{E_d})\). The trace norm distance to the mode vacuum is at most \(2\sqrt{Cd\,\rho(H_m)}\), by the pure-state fidelity bound, also for mixed states. This controls each Weyl and their joint product. By the Nelson estimate \(h\ge(1-\eta)H_m-C_\eta\), the true vacuum has finite free mean. Its two separate Weyl means thus differ from the free ones by \(O(\sqrt d)\). The required product of true means differs from the free joint value by at least \(\kappa/2\) for all sufficiently small \(d\). Consequently
\[
 \kappa/2\le2\sqrt{Cd\,\rho(H_m)},\qquad
 \rho(h)\ge c/d-C'.
\]
For infinite laboratory mean the conclusion is automatic. Otherwise the form comparison and positive spectral summation justify every estimate without an occupation cutoff. The constants do not depend on the competitor. The argument uses the exact product constraint only on two bounded local Weyl unitaries, with no Gaussian assumption on the interacting marginals.

\sect{Constructing the exact product}
\sub{Transfer of the constant momentum}
Write \(Q,P\) for the massive constant oscillator, \([Q,P]=i\), and \(c(f)=L^{-1/2}\int f\). The oscillator fields with that mode omitted have symplectic form
\[
 \sigma_{\rm osc}((g,f),(g',f'))=\int(gf'-fg')-c(g)c(f')+c(f)c(g'),
\]
where primes here label a second test. It equals the physical form for every pair of allowed labels, including labels from different arcs. Thus every ordered Weyl word has exactly the physical phase \(\exp[-i\sum_{j<k}\sigma_{jk}/2]\). Checking only individual characteristic functions without this phase would be insufficient.

Choose the smooth mean-zero \(\alpha\) equal to \(1/\sqrt L\) on both arcs with compensation inside the wide gap. Put \(X=\phi_{\rm osc}(\alpha)\), \(D=e^{iPX}\). In the spectral representation of \(P\) this is a family of ordinary oscillator Weyls. Direct conjugation gives
\[
 D^*\pi_{\rm osc}(f)D=\pi_{\rm osc}(f)+P(\alpha,f),\quad
 D^*QD=Q-X,\quad D^*PD=P.
\]
\[
 D^*\phi_{\rm osc}(g)D=\phi_{\rm osc}(g).
\]
On the allowed labels \((\alpha,f)=c(f)\), \(c(g)=0\). Therefore \(D^*W_{\rm osc}(g,f)D=W(g,f)\) on the enlarged space. In the output step \(DW(g,f)D^*=W_{\rm osc}(g,f)\). The two identities hold for exponentials of sums because conjugation acts on the whole generator, and for words by multiplication. The input trace after applying \(D\) retains the initial zero-mode correlations needed by the tests. Tensoring a fresh zero vacuum is done only at the output, before applying \(D^*\).

Explicitly one may take \(\alpha=L^{-1/2}-\sqrt L\,u\) with \(u\) a smooth unit-integral bump of fixed width inside the far gap. Its translates have bounded Sobolev norms of every fixed order. Start with \(\Omega\otimes\Omega\), apply \(D\) on each copy and trace out the constant oscillators. The two reduced inputs are independent. Each keeps its internal correlations.

\sub{The reference oscillators and the normalization of the currents}
For \(n\ne0\) identify the same canonical data with frequencies \(\nu_n=|k_n|\) instead of \(\omega_n=\sqrt{k_n^2+m^2}\). In real sine and cosine coordinates the squeeze has pair coefficient
\[
 \tfrac12\left(\sqrt{\omega_n/\nu_n}-\sqrt{\nu_n/\omega_n}\right)
 =O(|n|^{-2}).
\]
Its preserving coefficient is bounded. Square summability gives unitary identification \cite{shale}. The physical constant oscillator is never replaced by a massless one.

For \(\sigma=\pm1\) let \(j_\sigma(v)=\pi_{\rm osc}(v)+\sigma\phi_{\rm osc}(-\partial_xv)\).
An allowed \(g\) equals \(-\partial_x F\) with \(F\) supported in the same arc by integrating from the left endpoint. Hence
\[
 \phi_{\rm osc}(g)+\pi_{\rm osc}(f)=
 j_+((f+F)/2)+j_-((f-F)/2).
\]
Both current tests may have nonzero mean. Use the angular average coefficients
\(v_n=L^{-1}\int_0^L e^{-ik_nx}v(x)\,dx\). The creation coefficient of \(j_\sigma(v)\) is
\[
 i\sqrt{L/(2\nu_n)}(\nu_n-\sigma k_n)v_n .
\]
It selects \({\rm sign}(n)=-\sigma\), with magnitude \(\sqrt{4\pi|n|}|v_n|\). Use the oriented angle \(\theta_\sigma=-\sigma 2\pi x/L\) and let \(v^\sigma(\theta_\sigma)=v(x)\). Absorb the factor \(i\) into the oscillator phase. The two currents are therefore represented by
\[
 j_\sigma(v)=\sqrt{4\pi}\,J^{\sigma}(v^\sigma),\qquad
 J(v)=\sum_n v_n J_{-n},\quad [J_n,J_k]=n\delta_{n,-k}
 \tag{3}
\]
in the neutral towers, with \(v_n\) now taken in the indicated angular coordinate. In each oriented coordinate
\([J(G),J(v)]=i\av(G'v)\), where \(\av\) is normalized angular integration. The orientation and factor in (3) give \(-2i\sigma\int (\partial_xG)v\,dx\) in physical coordinates, in agreement with the canonical commutator.

\sub{Fermionic representation and sector maps}
Use the complex Neveu--Schwarz sea \cite{bt,agt}. Its one-particle modes are \(r\in\mathbb Z+1/2\) with negative modes filled. Let \(c_r\) satisfy the canonical anticommutation relations (CAR). In this notation \(J_n=\sum_r:c_r^*c_{r+n}:\), where colons subtract the sea expectation. The finite-energy commutator of these sums has cancelling bilinear part and central term \(n\delta_{n,-k}\) by counting modes crossing the sea. A matrix current \(J(A)\) uses the multiplication matrix of \(A\) in the same normal-ordered bilinear, with the copy indices included. The conformal energy \(L_0\) counts particles and holes with weights \(|r|\). On the two neutral chiralities the reference energy is \((2\pi/L)(L_{0,+}+L_{0,-})\).
The charge-\(q\) ground vector is the shifted sea of energy \(q^2/2\), annihilated by positive current modes. Negative modes generate the oscillator tower. Its character exhausts that sector by the coefficient of \(z^q\) in
\[
 \prod_{r=1/2,3/2,\ldots}(1+zt^r)(1+z^{-1}t^r)
 =\frac{\sum_{q\in\mathbb Z}z^qt^{q^2/2}}{\prod_{n\ge1}(1-t^n)} .
\]
Indeed the shifted sea fills the \(|q|\) lowest particle or hole levels, whose costs sum to \(q^2/2\). Current descendants have the oscillator inner products by (3) and the character equality follows from the Jacobi triple product. Thus the unitary \(T_q\) matching normalized descendants to the neutral basis removes exactly the term \(q\av(v)\) from the current and \(q^2/2\) from the energy. Hereafter \(J_q(v)\) denotes a current restricted to charge \(q\), with a test argument distinguishing it from a mode.

\sub{Rotation and compensation}
In the two-copy space rotate real colors by a smooth multiplication matrix \(O_d\) equal to the identity on \(A_d\) and a quarter turn on \(B_d\). Use fixed smooth flat transitions rescaled to the near gap and a fixed-width interval inside the far gap. Pull this same physical mask into each oriented coordinate. Its off-diagonal blocks across the sea are Hilbert--Schmidt since their squared norms are bounded by \(\sum_k |k|\|(O_d)_k\|_F^2\). Thus a CAR implementer exists \cite{ss}. Apply the two chiral rotations to the full joint density, retaining correlations between chiralities.

\paragraph{Charge compensation.} For a chiral charge \(q\), \(J_q(v)=J_{\rm osc}(v)+q\,{\rm av}(v)\). Choose a smooth real density \(\beta\) of angular average one with support inside the wide gap and \(G'=\beta-1\). In the convention \([J(G),J(v)]=i\,{\rm av}(G'v)\) use \(S_q=e^{-iqJ_0(G)}T_q\), where \(T_q\) identifies the oscillator towers. Then
\[
 S_q^* e^{iJ_0(v)} S_q
 = e^{-iq{\rm av}(\beta v)} e^{iJ_q(v)} .
\]
Indeed the displacement contributes \(-q\,{\rm av}(G'v)\), and \(T_q\) alone loses \(q\,{\rm av}(v)\). Both oriented coordinates use the same convention. The phase is identically one for each supported test, for every integer \(q\). Multiplication gives the same equality for a word, without replacing a product of Weyls by an exponential with its central phase dropped. A bare \(T_q\) fails this test.

Use translates of fixed smooth profiles in the far gap, reflecting the profiles with the coordinate. The outgoing sector projections commute with all outgoing current Weyls. Dephase in the \textbf{joint} charges of both chiralities and copies. The push-forwards of the positive diagonal blocks sum in trace norm with total trace one. The above equality therefore holds for the resulting state on every allowed word, even with correlated charges. For global energy probes the phase generally survives and must instead be differentiated or included as a charge term.

Return each neutral oscillator space to massive frequencies, tensor a fresh independent massive constant-mode vacuum and apply \(D^*\) on each copy. To evaluate any allowed Weyl word, first use the output identity of Section~4.1, then the sector identity above. What remains is the expectation of the outgoing oscillator current word just after the rotation.

Let \(P_i\) be the color projection onto copy \(i\). The pullback through the smooth real color rotation \(O_d\) sends a copy current to the matrix current \(v O_d^*P_iO_d\). The point-split scalar has factor \({\rm tr}(P_iO_d'O_d^*)=0\) since the matrix is real skew. The even bilinears on distinct copies commute. On the arcs both oriented chiralities select the same physical input copy on a given arc and distinct copies on the two arcs. A fermion sign disappears in the bilinear. Thus for any two finite Weyl words \(U_A,U_B\) the output expectation in either copy equals
\[
 \langle\Omega,U_A\Omega\rangle\,\langle\Omega,U_B\Omega\rangle .
\]
The two inputs are independent, and each retains its two chiralities together. The input identity in Section~4.1 supplies the original physical marginals. Separate normality extends the identity to the two von Neumann algebras.
For the scalar shift in the rotation formula, point splitting a diagonal bilinear multiplies the singular sea kernel by the inner product of a real unit row at two nearby points. Its deviation from one is quadratic in their separation since the derivative of the row is orthogonal to it. The sea kernel has only a simple pole. The scalar difference therefore vanishes. This calculation can be made on finite-excitation test vectors at fixed smooth mask. Equivalently the two current generators implement the same one-parameter action on the CAR fields, with their scalar difference fixed by that sea expectation. Thus there is no additional central phase on exponentiation.

\sect{Energy of the rotation and the input graph norm}
We distinguish the second moment needed before rotation from the first moment used after it. All constants are uniform for sufficiently small gaps. The far-gap profiles can be translates of fixed smooth functions.

\sub{Shear and squeeze}
Here \(H_{m,i}\) denotes the original free energy on copy \(i\). The physical kinetic form of the nonconstant momentum is changed under \(D\) by
\(P\pi_{\rm osc}(\alpha)+P^2\|\alpha\|^2/2\).
The change of the zero oscillator potential is
\(-m^2QX+m^2X^2/2\).
For \(D^*\) the cross terms reverse sign. Products on distinct factors obey the commuting square estimate, for example
\(\|QXz\|\le\|(Q^2+X^2)z\|/2\).
The free field ladder bounds on each number sector give
\[
 \|X^2z\|+\|\pi_{\rm osc}(\alpha)^2z\|+
 \|P^2z\|+\|Q^2z\|\le C\|(1+H_m)z\|.
\]
Indeed the one-particle test vectors have uniformly bounded norms, the sector shifts are bounded and \(H_m\ge mN\). Apply the finite-dimensional identities first to finite Fourier truncations of \(\alpha\). The unitaries converge strongly by the spectral representation of \(P\). Uniform graph bounds and weak closedness of the graph give the operator-domain result. Cauchy--Schwarz on the cross terms gives the same comparison at form level.

For the squeeze of Section~4.2 the occupation coefficients after conjugation are bounded by fixed multiples of the input frequencies since the frequency ratio is bounded. The vacuum term is summable by \(\sum_{n\ne0}\omega_n|n|^{-4}<\infty\). The pair kernel of the energy has entries \(O(|n|^{-1})\), hence is Hilbert--Schmidt. Its two-creation and two-annihilation operators are bounded on sector \(j\) by \(C(j+1)\) by symmetric tensor contraction. This gives the graph comparison in both directions by finite-mode squeezes with convergent implementer phases. The first-moment comparison follows also by squaring the two terms of each transformed annihilator separately and using the CCR.

The reduced nonconstant-mode second energy moment is bounded by the full second moment since the zero and oscillator energies are commuting nonnegative operators. Consequently the actual density \(\rho_{\rm in}\) of the two copies entering the CAR rotation has bounded second conformal energy moment. Write \(N_F\) for the total number of particle and hole excitations. For each species \(k\) excitations cost at least \(\sum_{j=1}^k(j-1/2)=k^2/2\). There are only finitely many species. Comparing joint eigenvalues with the summed \(L_0\) gives
\[
 (1+N_F)^2\le C(1+L_0),\qquad
 \Tr\,\rho_{\rm in}(1+N_F)^4\le C .\tag{4}
\]

\sub{Quadratic output energy}
For a fermionic wave function \(v\) and the angular Fourier multiplier \(|D_\theta|\), the preserving block is controlled by
\[
 \||D_\theta|^{1/2}O_d v\|^2
 \le C\left(\||D_\theta|^{1/2}v\|^2+d^{-1}\|v\|^2\right).
\]
In the half-derivative difference quotient on the double circle use the ordinary difference of \(v\) and the bound \(C\min(1,|u|/d)\) for the multiplier difference. Its squared integral with weight \(u^{-2}\) is \(O(d^{-1})\). The projections commute with the energy weight. Apply this inequality to the vector of annihilators acting on input vectors, first on a finite-energy core. The preserving energy is bounded by \(C\langle L_0+d^{-1}N_F\rangle\). For a creation row the CAR bound its squared norm on a unit vector by the squared row norm. A transfer of \(k>0\) has \(k\) crossing particle--hole pairs, each of summed energy \(k\). Both signs together cost at most
\[
 C\sum_{k\ne0}k^2\|(O_d)_k\|_F^2
 =C\av\|O_d'\|_F^2=O(d^{-1}).
\]
The near transition has width comparable to \(d\) in fixed angular units. The return has fixed width. The two-term norm inequality and positive summation thus give \(O(d^{-1})\) for the rotated density. Joint dephasing preserves this mean. On charge \(q\), the compensating Weyl displaces each current oscillator by a fixed smooth vector times \(q\), giving energy at most \(2H_{\rm cur}+Cq^2\) where \(H_{\rm cur}\) is the oscillator part. This is controlled by the charged energy \(H_{\rm cur}+q^2/2\). Summation over all sectors, the reverse squeeze and the inverse shear therefore give
\[
 \rho_d(H_{m,1}+H_{m,2})\le C/d \tag{5}
\]
for the physical output \(\rho_d\). It remains to estimate the original potential on this same density.

\sect{Pullback of the laboratory Wick polynomial}
\sub{The zero oscillator and charge terms}
For a probability mollifier of width \(0<\epsilon\le d\) the inverse shear pulls the physical field back to
\[
 Q/\sqrt L+\phi_{{\rm osc},\epsilon}(x)+X/\sqrt L .
\]
The fresh zero vacuum removes exactly its own Wick variance when averaged. Indeed for an independent centered Gaussian \(Z\) of variance \(v\), averaging \((Z+y)^4-6(v+w)(Z+y)^2+3(v+w)^2\) gives \(y^4-6wy^2+3w^2\). The remaining subtraction is the massive nonzero-mode variance \(\sigma_{m,\epsilon}\), \textbf{without} adding a variance for \(X\). Pulling the remaining oscillator observable back through the sector maps replaces any level-one test \(v\) by \(v-{\rm av}(\beta v)\,1\) on the outgoing charged space. This follows by the spectral group identity in Section~4.4 and includes charge fluctuations of every order. It is legitimate for moments by equality of spectral laws, with integrability checked below.

Take the mollifier \(\zeta_{\epsilon,x}\) of integral one in physical length. Let \(h_{\epsilon,x}\) and \(H_\alpha\) be mean-zero periodic primitives with physical derivatives \(\zeta_{\epsilon,x}-1/L\) and \(\alpha\), respectively. Define \(p_x=h_{\epsilon,x}+H_\alpha/\sqrt L\). Then
\[
 \phi_{{\rm osc},\epsilon}(x)+X/\sqrt L
 =-\tfrac12\big(j_+(p_x)-j_-(p_x)\big).
\]
By (3), the oriented chiral tests are \(a_\sigma p_x^\sigma\), \(a_\sigma=-\sigma\sqrt{\pi}\). In the following formulas suppress the chirality superscript and use \(x\) also for the center in its oriented coordinate. Before sector repair the current test must be replaced by
\[
 a h_{\epsilon,x}(y)+b_x(y),\qquad
 b_x(y)=a H_\alpha(y)/\sqrt L-a\av(\beta p_x).
\]
The last term multiplies the current at constant test, hence the actual outgoing charge. The identities hold for spectral laws by applying the sector formula at every real parameter. All these observables commute with the outgoing charges before the rotation is pulled back. In particular the global moments are not computed by setting those charges to zero.

In one chirality the final matrix symbol on the incoming space is therefore
\[
 A_x(y)=[a h_{\epsilon,x}(y)+b_x(y)]M(y),\qquad M(y)=O_d(y)^*P_iO_d(y).
\]
Here \(h_{\epsilon,x}\) is the translated mean-zero primitive of the mollifier minus the constant density, \(a\) carries the signed canonical factor, and \(b_x\) contains the smooth primitive of \(\alpha\) and the constant compensator tests. Its first two \(y\)-derivatives and its value are uniformly bounded. In particular all these terms use the \textbf{same} copy projector. Reflected coordinates are used in the other chirality. Set
\[
 S_x(y)=[a h_{\epsilon,x}(y)+b_x(x)]M(x),\qquad R_x=A_x-S_x .
\]
Use \(Y=J(S_x)+J(R_x)\) for the summed field. At fixed \(x\), \(J(S_x)\) alone is an abelian free current after a constant color rotation. The added constant current commutes with it and kills the sea. Its sea distribution is centered Gaussian with variance \(s=\sigma_{0,\epsilon}\), the nonzero massless reference variance. This is an auxiliary contraction identity. The actual incoming density need not be Gaussian.

\sub{A check on the subtraction coefficient}
The jump primitive is bounded with bounded variation. The other test terms are smooth in the integration variable with uniformly bounded derivatives through order two. To see the exact sea variance, write
\(Z_n=\int e^{-ik_n y}\zeta_{\epsilon,x}(y)\,dy\).
The magnitude of the \(n\)-th averaged Fourier coefficient of the primitive is \(|Z_n|/(2\pi |n|)\) for \(n\ne0\). Each level-one chiral current has vacuum variance \(\sum_{n>0} n|v_n|^2\). Constant color rotation at fixed \(x\) preserves the sea. The two independent chiral contributions therefore give
\[
 s=2\pi\sum_{n>0}\frac{n|Z_n|^2}{4\pi^2n^2}
   =\frac{1}{2L}\sum_{n\ne0}\frac{|Z_n|^2}{|k_n|},\qquad
 \sigma_{m,\epsilon}=\frac{1}{2L}\sum_{n\ne0}\frac{|Z_n|^2}{\omega_n}.
 \tag{6}
\]
This verifies the coefficient of the divergent subtraction. The difference \(\Delta=s-\sigma_{m,\epsilon}\) is uniformly bounded by summability of \(O(|n|^{-3})\). With the zero oscillator already integrated out, the required quartic in the current variables is exactly
\[
 \underbrace{Y^4-6sY^2+3s^2}_{\mathcal P_4(Y)}
 +6\Delta\underbrace{(Y^2-s)}_{\mathcal P_2(Y)}+3\Delta^2 .\tag{7}
\]
Here \(s\) and \(\Delta\) are independent of the center for the translated mollifier. Neither the variance of the transformed input nor a variance of the full matrix current has been used to set the subtraction.

\sect{Closed contractions through degree four}
Work first at fixed positive \(\epsilon,d\). Each vertex is a sea-normal-ordered complex fermion bilinear. It has one original annihilation and one original creation slot. Put an arrow \(i\to j\) when annihilation at \(i\) contracts with creation at \(j\). No loops of length one occur. Each vertex has at most one incoming and one outgoing arrow. The allowed diagrams are partial injective maps with no fixed points, before summing over color and chirality. Different chiralities do not contract. The two possible directions of an edge encode the two sea projections.

Write \(P_\pm\) for the projections onto positive and negative half-integer modes. In the sea convention an arrow from an earlier to a later vertex inserts the positive-frequency projection \(P_+\), and the reverse arrow inserts \(P_-\). Following an open path gives an ordered product of multipliers separated by projections. Its endpoints are a bounded preserving block for equal signs, or a two-creation vector or two-annihilation covector for opposite signs, via the particle--hole identification. A closed component gives the trace of the cyclic product with its Wick sign. This follows directly by summing the shared mode indices of the contracted slots. Isolated vertices are paths of length one.

\begin{center}
\small
\begin{tabular}{r|rrrrr}
Edges & No cycle & One 2-cycle & One 3-cycle & One 4-cycle & Two 2-cycles\\ \hline
0 & 1 & 0 & 0 & 0 & 0\\
1 & 12 & 0 & 0 & 0 & 0\\
2 & 36 & 6 & 0 & 0 & 0\\
3 & 24 & 12 & 8 & 0 & 0\\
4 & 0 & 0 & 0 & 6 & 3\\ \hline
\end{tabular}
\end{center}
The entries count the possible patterns on four ordered vertices. In particular there are \(4!\) Hamiltonian paths and \(2\binom43\) oriented triangles. The count at \(k\) edges is
\(\sum_{j=0}^k(-1)^j\binom4j\binom{4-j}{k-j}^2(k-j)!\)
by exclusion of fixed points, giving 108 patterns in total.

\textbf{Pure closed vertices.} A closed component contributes the same signed weight relative to a fixed exterior diagram as in its isolated vacuum contraction. One can move the complete two-leg vertices together preserving their internal order and the exterior order. The permutation is even and no contracted edge connects the two groups. The permutation computes the Wick sign and leaves the current operator ordering intact.

Number the two slots of vertex \(i\) by \(2i-1,2i\) in creator--annihilator order. For complete contractions pair \(2i\) with \(2j-1\) for each arrow \(i\to j\). The sign is \((-1)\) to the number of interleaved pairs, since nested pairs require an even number of transpositions. For the six four-cycles, the signs in order are
\[
 \begin{array}{c|rrrrrr}
 \text{cycle}&1234&1243&1324&1342&1423&1432\\ \hline
 \text{sign}&+&-&-&-&-&+
 \end{array}
\]
The projected traces differ, so these signs alone imply no cancellation. Let \(Y_S\) be the sum of the pure currents at the chosen center. The sea characteristic function is \(e^{-s t^2/2}\), by the constant rotation and the oscillator vacuum in (3). Hence the two pure triangle contractions sum to zero. At degree four the three double-pair partitions each contribute \(s^2\). The signed sum of the six connected pure cycles is consequently
\[
 \langle Y_S^4\rangle_{\rm sea}-3\langle Y_S^2\rangle_{\rm sea}^2
 =3s^2-3s^2=0 .
\]
This sums the full current after removing finite internal index cutoffs at fixed \(\epsilon\). It does not assume Gaussian cumulants for truncated currents or for \(Y\).

\textbf{Pure pairs inside arbitrary exteriors.} Tag a pure closed pair in \(Y^4\). Summing over its six placements and leaving the other two vertices completely arbitrary gives \(6sY^2\), including both possible open orientations, a mixed or regular exterior pair, and the empty edge pattern. A fully pure double pair has been tagged twice. There are three such partitions, hence the union of diagrams containing a pure pair contributes \(6sY^2-3s^2\). The reference polynomial \(Y^4-6sY^2+3s^2\) removes exactly this union. The second polynomial removes its one pure pair. This accounts also for a pure pair interleaved with an exterior edge. There is no disconnected triangle with an additional cycle at degree four.

All surviving cycles have a regular vertex. No cancellation was applied to a mixed cycle, to a pure open chain, or to a fluctuating total charge in the physical density.

\sect{Uniform estimates for the remaining contractions}
Put \(\ell_d=1+\log(1/(md))\). All spatial bounds below hold for every sufficiently small \(d\) and uniformly for \(0<\epsilon\le d\). The angle convention changes only fixed constants.
\sub{Moving a regular factor through projections}
Write \(R_x=[ah_{\epsilon,x}+b_x](M-M(x))+(b_x-b_x(x))M(x)\). In the jump interval the undifferentiated differences are \(O(\epsilon/d)\) and \(O(\epsilon)\). A product \(B\) of at most four symbols containing a regular factor satisfies
\[
 \|B\|_\infty+\|B'\|_1\le C,\qquad
 \|B'\|_2^2+\|B''\|_1\le C/d .
\]
Indeed two jump derivatives cost \(O(\epsilon^{-2})\) on length \(O(\epsilon)\) but retain the difference. One jump derivative paired with a derivative of the difference costs \(O(d^{-1})\) after integration. The first derivative squared at the jump costs at most \(C(\epsilon/d)^2/\epsilon\). Elsewhere the mask's variation, squared derivative integral and second derivative integral are respectively \(O(1),O(d^{-1}),O(d^{-1})\). These arguments require no uniform derivative in \(x\).

For opposite half-space projections the squared Hilbert--Schmidt norm of \(P_+BP_-\) is bounded by \(C\sum |n|\|\widehat B(n)\|^2\). Use variation up to \(1/d\) and \(d\sum n^2\|\widehat B(n)\|^2\) above it to get \(O(\ell_d)\). A dyadic crossing of transfer \(N\le |n|<2N\) has rank \(O(N)\) and trace norm at most
\[
 CN\left(\sum_{N\le |n|<2N}\|\widehat B(n)\|^2\right)^{1/2}
 \le C\min(N^{1/2},d^{-1}N^{-1/2}).
\]
Here the second bound uses the two \(L^1\) derivative estimates separately. Summing the two geometric ranges gives \(O(d^{-1/2})\), also for the opposite crossing.

For a regular multiplier between equal signs and a crossing to its right, the exact ordered identity is
\[
 P_\sigma B P_\sigma A P_\tau
 =P_\sigma (BA)P_\tau-P_\sigma B P_{-\sigma} A P_\tau .
\]
The second term has a regular crossing. The first shortens the chain and retains regularity, even when \(A\) and \(B\) fail to commute. Use the adjoint identity toward the left. A chain with opposite endpoints must encounter a crossing. A directed closed cycle has both signs because an ordering of distinct vertices around a circle has an ascent and a descent. Cut the trace on a same-sign run and merge toward a crossing, or use an existing regular crossing directly. At each fixed smoothing the original cycle has two Hilbert--Schmidt crossings and is trace class, so cyclic regrouping here is legitimate. Only finitely many terms arise. The resulting bound is \(O(\sqrt{\ell_d})\) in Hilbert--Schmidt norm for a mixed open crossing and \(O(d^{-1/2})\) in trace norm for a mixed cycle. Preserving open blocks need only the bounded multiplier norms.
\sub{Integrating the pure open crossings}
For a pure chain of length \(j\le4\) strip off the bounded color and constant-test coefficients at \(x\). The remaining kernel is a finite sum of terms with phase \(e^{\pm i(p-r)x}\) on the two external sea indices. In each chain all intermediate phases telescope in the same chirality. The half-space projections are diagonal. Each primitive Fourier coefficient is bounded by \(C/(1+|n|)\). The constant-test term has transfer zero. Removing restrictions on the internal indices bounds the absolute amplitude by
\[
 C_j\frac{\log^{j-1}(2+|p-r|)}{1+|p-r|}.
\]
This follows by splitting each convolution into the two regions where one index is at most half the transfer, the remaining comparable region, and the inverse-square tail.

For a crossing there are \(|n|\) external pairs of transfer \(n\). Treat a chain as a vector in the two external slots. Its Gram kernel is a finite sum of bounded coefficients at \(x,x'\) times translated scalar kernels with Fourier coefficients bounded by
\[
 C\frac{\log^{2j-2}(2+|n|)}{1+|n|}.
\]
The estimate holds for cross terms after the finite coefficient expansion as well. Hausdorff--Young gives every fixed finite \(L^p\) bound for \(p\ge2\), since the coefficient sequence is uniformly in \(\ell^{p/(p-1)}\). Finite volume gives smaller exponents. This yields uniform absolute row and column \(L^p\) bounds. It gives no pointwise diagonal bound and none is used.

Fix a remaining contraction pattern. Before exterior antisymmetrization order the external slots so \(z_x\) is the tensor of creation pairs, \(w_x\) that of annihilation pairs, and \(D_x:E\to F\) the tensor of preserving blocks. Empty products are scalars. The absolute Gram for \(z\) or \(w\) is a product of at most four absolute chain Grams. Mixed crossing Grams cost \(C\ell_d\) by Cauchy--Schwarz, and H\"older with exponent four controls all pure factors. Both Schur integrals are therefore bounded by \(C\ell_d^4\). For \(T_z u=\int z_x u(x)\,dx\), Schur applied to \(T_z^*T_z\) gives \(\|T_z\|\le C\ell_d^2\), and similarly for \(w\).

If \(c_x\) is the scalar cycle weight, the integrated kernel from the annihilation slots and \(E\) to the creation slots and \(F\) is, up to fixed permutations,
\[
 (T_z\otimes 1_F)\ \mathcal M_{c_xD_x}\ (T_w^*\otimes 1_E).
\]
This identity follows on elementary tensors by evaluating the middle multiplication on \(\langle w_x,u\rangle e\). It is valid with an empty creation or annihilation side too. Thus even a position-dependent mixed trace cannot spoil the phase estimate. It is inserted \textbf{between} the two maps using its supremum. With zero or one cycle this costs at most \(C(1+d^{-1/2})\ell_d^4=O(d^{-1})\). With two cycles there are no external legs and the two trace bounds give \(C/d\) directly. This last case matters because multiplying \(d^{-1}\) by another logarithm would not suffice.
\sub{From integrated kernels to forms}
For \(l\) creation and \(r\) annihilation legs, the integrated kernel norm is multiplied on sector \(n\ge r\) by at most
\[
 C\frac{\sqrt{n!(n-r+l)!}}{(n-r)!}\le C'(1+n)^{(l+r)/2}.
\]
Indeed extracting \(r\) slots and inserting \(l\) uses the normalized wedge maps on either side of the kernel tensored with the spectator identity. Here \(l+r\le8\). The sector shift is bounded, so sandwiching by \((1+N_F)^{-2}\) on both sides suffices. This gives a signed expectation \(O(d^{-1})\) for both reference Wick polynomials on the actual incoming density by the fourth number moment. No fourth moment of the repaired density's fermion number has been assumed.

At fixed smoothing the preserving blocks are bounded and the pair blocks are Hilbert--Schmidt. Each matrix current changes excitation number by at most two with sector bound \(C_{d,\epsilon}(n+1)\). Finite-sector vectors are analytic for sufficiently small parameter by iteration of that bound. The square of each current is bounded from the graph of \((1+N_F)^2\). Finite-mode compressions converge on each finite sector by strong convergence of preserving blocks and Hilbert--Schmidt convergence of pair blocks. This justifies the Wick expansion on finite sectors and extension by graph approximation, using \(\|Y^2v\|^2\) for the fourth spectral moment. For fixed \(d,\epsilon\) the estimates are bounded uniformly in \(x\) by smoothness on the circle. Only after this identification are the uniform integrated estimates used. In particular there is no inference of a uniform fourth point-field moment from a bound on the smeared energy.

For detail on limits of the internal sums, fix the smooth symbols first. A path with a crossing has at least one Hilbert--Schmidt factor. The other compressed blocks and their adjoints converge strongly and are uniformly bounded. Approximating that factor by finite rank gives convergence in Hilbert--Schmidt norm. In a trace there are at least two crossings, so the same argument and the trace ideal inequality give trace convergence. Preserving paths without a crossing converge strongly. This justifies both the slot expansion and the pure cycle summation before the regulator is removed.

\sect{Removal of the regulator and conclusion}
By (4), (6), (7) and the integrated form estimates we obtain, for either output copy and all \(0<\epsilon\le d\),
\[
 |\rho_d(V_{i,\epsilon})|\le C/d,\qquad
 \rho_d((V_{i,\epsilon})_-)\le\tau\rho_d(H_{m,i})+C_\tau\le C'/d .
\]
It follows that the positive mean is at most \(C''/d\). Wick isometry gives convergence of the laboratory potentials in the original Gaussian \(L^2\). At fixed \(d\) take an almost surely convergent regulator subsequence. This imposes no restriction on the gap.

More explicitly, in the Gaussian representation a spectral decomposition of the fixed normal output gives a probability density \(\sum_j p_j|z_j|^2\). Almost sure convergence for the reference measure transfers to this density. Fatou applies to \((V_{i,\epsilon})_+\) alone. Estimate (2) applies also to \((V_i)_-\) itself. Thus both terms of the original form are finite in mean. The construction of \(\rho_d\) used no mollifier. Together with (5) this gives \(\rho_d(h_1+h_2)\le C/d\), including the fixed vacuum shifts.

Each reduced state obeys (1) and has mean at most this sum. Section~3 bounds every such competitor from below by \(c/d\) for sufficiently small gaps, after absorbing the additive constant. This proves the theorem. \hfill\(\square\)

\section*{Author disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.


\begin{thebibliography}{9}
\bibitem{R22} L. Tao, \emph{The energy of exact local vacuum products in the massive $\lambda\phi^4_2$ model on a circle}, Zenodo v1 (2026), \href{https://doi.org/10.5281/zenodo.25466534}{doi:10.5281/zenodo.25466534}.
\bibitem{circle} C. G\'erard and C. D. J\"akel, \emph{On the relativistic KMS condition for the \(P(\phi)_2\) model}, arXiv:math-ph/0609088, Sec.~4.3.
\bibitem{gross} L. Gross, \emph{Logarithmic Sobolev inequalities}, American Journal of Mathematics \textbf{97} (1975), 1061--1083.
\bibitem{shale} D. Shale, \emph{Linear symmetries of free boson fields}, Transactions of the American Mathematical Society \textbf{103} (1962), 149--167.
\bibitem{bt} M. Bischoff and Y. Tanimoto, \emph{Construction of wedge-local nets of observables through Longo--Witten endomorphisms. II}, arXiv:1111.1671, Secs.~3.2--3.3.
\bibitem{agt} M. S. Adamo, L. Giorgetti and Y. Tanimoto, \emph{Wightman fields for two-dimensional conformal field theories with pointed representation category}, arXiv:2301.12310, Sec.~6.
\bibitem{ss} D. Shale and W. F. Stinespring, \emph{Spinor representations of infinite orthogonal groups}, Journal of Mathematics and Mechanics \textbf{14} (1965), 315--322.
\end{thebibliography}
\end{document}